\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,stmaryrd,mathtools,booktabs,float}
\usepackage{microtype}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{bracketleftBig}{005B}
  \pdfglyphtounicode{bracketrightBig}{005D}
  \pdfglyphtounicode{llbracket}{27E6}
  \pdfglyphtounicode{rrbracket}{27E7}
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{intersectiondisplay}{22C2}
  \pdfglyphtounicode{intersectiontext}{22C2}
  \pdfglyphtounicode{uniontext}{22C3}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{logicalordisplay}{22C1}
  \pdfglyphtounicode{mapsto}{007C}
\fi
\usepackage[a4paper,margin=29mm,top=25mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{12485B}
\usepackage[unicode,colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Xuyang Peng},
  pdftitle={Scott Models and the Complexity of the Omega Rule},
  pdfkeywords={lambda calculus, Scott continuity, omega rule, analytical hierarchy, Boehm trees, Lean 4}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\He}{\mathcal H\eta}
\newcommand{\Ho}{\mathcal H_\omega}
\newcommand{\ew}{\mathrel{=_{\omega}}}
\newcommand{\scott}{\mathrel{=_{\rm Sc}}}
\newcommand{\pione}{\Pi^1_1}
\newcommand{\BT}{\operatorname{BT}}
\newcommand{\bred}{\twoheadrightarrow_{\beta\eta}}
\newcommand{\parred}{\Rightarrow}
\newcommand{\li}{\operatorname{live}}
\newcommand{\barp}{\operatorname{Bar}}
\newcommand{\code}[1]{\ulcorner #1\urcorner}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\veca}{\vec A}
\newcommand{\calF}{\mathcal F}
\newcommand{\hstar}{\mathcal H^+}
\newcommand{\gate}{\mathsf g}
\newcommand{\Hole}{\square}
\newcommand{\src}[1]{\texttt{\detokenize{#1}}}
\newcommand{\cG}{\mathcal G}
\newcommand{\term}[1]{\mathsf{#1}}
\newcommand{\I}{\term I}
\newcommand{\K}{\term K}
\newcommand{\J}{\term J}
\newcommand{\KK}{\term K'}
\newcommand{\T}{\term T}
\newcommand{\W}{\term D}
\newcommand{\Y}{\term Y}
\newcommand{\den}[1]{\llbracket #1\rrbracket}
\newcommand{\End}[1]{[#1\to #1]}
\newcommand{\meet}{\mathbin{\wedge}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\up}{\mathord{\uparrow}}
\newcommand{\dn}{\mathord{\downarrow}}
\newcommand{\red}{\twoheadrightarrow_\beta}
\newcommand{\nat}{\mathbb N}
\newcommand{\cA}{\mathcal A}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\title{Scott Models and the Complexity of the Omega Rule}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We construct a closed $\beta\eta$-normal abstraction $\Psi$ such that
the set of indices $n$ for which $\Ho$ proves $\Psi c_n=\Psi c_0$
is $\pione$-complete under primitive recursive injections.
This proves Barendregt's conjecture on the least sensible theory
closed under the $\omega$-rule. All the instances $\Psi c_n$ on
Scott numerals have the same value in every reflexive pointed dcpo,
the same B\"ohm tree and exactly the same $\beta$-normal results
in every context. We detect infinite paths by finite computations
on a stream of arguments. To prove equality in Scott models we
construct continuous approximations to a recursion guard. The
same method gives a closed term $U$ whose value is least among
closed-term values in every such model. For $\I=\lambda x.x$,
all these models satisfy $U=U\I$, yet $U\ne_{\beta\eta}U\I$.
This answers Honsell's equational completeness question.
The least closed-term value, the completeness results and
the classification of the instances are formalized in Lean~4.
\end{abstract}

\section{Introduction}

How hard can it be to prove two closed $\lambda$-terms equal when
every Scott model gives them the same value? For $\Ho$, the full
complexity of the word problem occurs among the numeral instances
of one closed normal form.

Terms are finite, untyped and taken up to $\alpha$-conversion.
Write $\red$ for reduction by zero or more $\beta$-steps.
A term is \emph{unsolvable} if it has no $\beta$-head normal form.
A sensible theory equates all unsolvable terms. Write $M\ew N$ for
provable equality in $\Ho$, the least congruence containing
$\beta$-conversion, equating all unsolvables and satisfying
\[
       \frac{M X=N X\quad\text{for every closed term }X}{M=N}
       \quad(\omega).
\]
It suffices to apply this rule to closed $M,N$
(Section~\ref{omega}). The Scott numerals are $c_0=\lambda z p.z$
and $c_{n+1}=\lambda z p.p\,c_n$.

For closed terms write $M\scott N$ if their denotations agree
in every reflexive pointed dcpo with its full Scott-continuous
function space (Section~\ref{core}). We use the lightface class $\pione$,
and completeness will always be under primitive recursive
one-one reductions.

\begin{theorem}\label{joint}
There is a closed $\beta\eta$-normal abstraction $\Psi$ such that,
for $M_n=\Psi c_n$, the set $\{n:M_n\ew M_0\}$ is $\pione$-complete.
For every $n$, $M_n\scott M_0$ and
the B\"ohm trees of $M_n$ and $M_0$ coincide. For every context
$C$, possibly open, and
every $\beta$-normal form $B$,
\[
             C[M_n]\red B\quad\Longleftrightarrow\quad C[M_0]\red B .
\]
\end{theorem}

We can also prescribe the entire relation on indices
(Theorem~\ref{classification}). For any $\pione$ set $E$, there is
a $\Psi$ with the same agreement of denotations, trees and normal
results such that, for $E^+=\{0\}\cup\{e+1:e\in E\}$,
\[
  M_i\ew M_j \quad\Longleftrightarrow\quad
       i=j\ \text{ or }\ i,j\in E^+ .
\]
The least sensible extensional theory $\He$ separates the instances
pairwise. Each $M_n$ has just one $\beta\eta$-redex, at the root.

\begin{theorem}[Barendregt's conjecture]\label{barendregt}
The sets of G\"odel numbers of provable equations of $\Ho$, both
for closed terms and for arbitrary terms, are $\pione$-complete.
For one fixed closed term, even its class among closed terms is
$\pione$-complete.
\end{theorem}

Barendregt, Bergstra, Klop and Volken~\cite[\S3]{BBKV} connected
well-foundedness of trees with provability in $\Ho$. Their
construction gave the implication from well-foundedness to
provability and led to the conjecture
\cite[Theorem~17.4.14 and Conjecture~17.4.15]{Bar}.
Intrigila and Statman~\cite{IS} proposed a proof using a special
form of infinitary derivation. Manzonetto~\cite[\S6.6, Problem~6]{Man}
reported difficulties in that proof and listed the conjecture as
open. We prove the converse directly on terms by transferring finite
machine runs through contexts. A successful run reads only a finite
part of a stream, although choosing the stream can require an entire
infinite path.

\paragraph{Equational completeness.}
Honsell's Problem~22 on the TLCA list~\cite{TLCA} asks whether
a continuously complete model can have exactly the theory
$\lambda\beta$ or $\lambda\beta\eta$, and whether the respective
classes of models separate every pair outside the corresponding
conversion relation. We answer both questions negatively, using
$\I=\lambda x.x$ and the same pair of terms throughout.

\begin{theorem}\label{main}
The closed term $U$ defined in~\eqref{eq:witness} has no weak head
normal form and satisfies $U\ne_{\beta\eta}U\I$. For every Scott
model $D$ and every closed term $M$,
\[
       \den{U}^D\le\den{M}^D,\qquad \den{UM}^D=\den{U}^D .
\]
\end{theorem}

In particular the common theory of all Scott models strictly
contains $\lambda\beta$, and that of the extensional ones strictly
contains $\lambda\beta\eta$. Proposition~\ref{rep} recovers our
model structure from Honsell's formulation in terms of
representability of all continuous self-maps.

Selinger~\cite[Corollary~2.4]{Sel} showed that in an ordered model
with either exact theory, distinct closed-term values must be
incomparable. Bucciarelli and Salibra~\cite[Theorem~44]{BS} found
an extra equation common to all graph models.
Berline, Manzonetto and Salibra~\cite{BMS} proved that for
each finite list of closed normal forms there is an unsolvable
term below all of them in every graph model. They pointed out
the difficulty of finding an explicit example even for $\I$.
Carraro and Salibra~\cite[Theorems~42 and~44]{CS} excluded both
exact theories for individual iweb-models and proved that all
extensional reflexive Scott domains satisfy a common extra equation.
Their Scott domains are algebraic and bounded complete.
Theorem~\ref{main} allows arbitrary pointed dcpos. We use the dcpo
convention of Honsell and Plotkin~\cite[\S2]{HP} throughout
(see also~\cite[\S\S2.4--2.5]{Car}). Continuity preserves all
directed suprema. This matters in Lemma~\ref{tests}, where the
directed family of finite test sets need not have a cofinal sequence.
The choice of maps matters. Di~Gianantonio, Honsell and
Plotkin~\cite[Definitions~3--4 and Theorem~5]{DHP} obtained an exact
$\lambda\beta\eta$ model on a poset with suprema of $\omega$- and
$\omega_1$-chains, using maps required to preserve the latter suprema.

\paragraph{How the constructions fit together.}
In a fixed model, let $\cA$ consist of the idempotents $xx=x$ below
every closed-term value. On $\cA$ application computes binary meets.
A continuous right adjoint on each principal ideal lets us extract
compact elements by finite tests. A minimal pair of incompatible
compact elements would give a dcpo of common upper bounds in $D$
with a least member, itself in $\cA$. This yields $a=\max\cA$
(Sections~\ref{core}--\ref{greatest}).

The branching recursions in Theorem~\ref{joint} have the same
unfolding law. Why should they select the same fixed point?
We insert a guard that returns the identity on every depth
numeral $d_j$. In each model it is a directed supremum of
approximations returning $a$ on a whole tail of the sequence.
Truncating a simple loop this way gives a closed name for $a$
(Section~\ref{witness}). For the branching recursions, truncation
bounds each value from above by the supremum of the finite
unfoldings from $a$. Since $a$ lies below every closed-term value,
each such unfolding is also a lower bound. This forces the least
fixed point above $a$ (Proposition~\ref{scott}).

For $\Ho$, we encode a tree by deciding at each state whether to
continue the recursion or switch to a fixed reference term.
The two choices have the same visible branching structure.
Well-founded induction proves equality with the reference when
every path stops. Along an infinite path, suitable arguments
continually expose the recursive call. The test of
Section~\ref{hit} detects which self-application recurs, even
after passing to $\Ho$. This proves the converse in
Section~\ref{path} and allows us to put a complete set into
the numeral arguments of $\Psi$. Section~\ref{classes} follows a
different path, through successive right branches, to separate
the instances in $\He$.

Section~\ref{lean} gives a guide to the accompanying Lean~4 proofs, available at
\begin{center}
\small\url{https://github.com/Galuisss/scott-models-and-the-complexity-of-the-omega-rule}
\end{center}

\section{Idempotents below every closed term}\label{core}

A directed set is nonempty and contains an upper bound of each pair
of its members. A dcpo has suprema of all directed sets. It is pointed if it has
a least element $\bot$. A map is
Scott-continuous if it is monotone and preserves these suprema.
We abbreviate Scott-continuous to continuous. A Scott-closed set
is a lower set closed under directed suprema. Its complement is Scott
open. We use the fact that a directed set whose supremum belongs to a
Scott open set has a cofinal part in that open set.

A \emph{Scott model} consists of a pointed dcpo $D$ and continuous maps
\[
       D \ \xrightarrow{\ F\ }\ \End D
            \ \xrightarrow{\ G\ }\ D,\qquad
       F\circ G=\id_{\End D},
\]
where $\End D$ contains \emph{all} Scott-continuous self-maps,
ordered pointwise. The model is extensional if $G\circ F=\id_D$
as well.

Fix a model $D$. Write $x y=F(x)(y)$, associating to the left. For
an environment $\rho$, interpret variables by $\rho$, application by
this operation, and abstraction by
\[
  \den{\lambda x.M}_\rho=G\bigl(d\mapsto\den{M}_{\rho[x:=d]}\bigr).
\]
Directed suprema of functions are pointwise. Evaluation is continuous
jointly in both arguments, since for a directed family of pairs the
diagonal is cofinal in the product of its two projections. It follows
by structural induction that interpretation is continuous in the
environment. The abstraction clause uses pointwise suprema to curry
the interpretation of the body. Substitution and $FG=\id$ give
$\beta$-soundness. If $GF=\id$ as well, the interpretation also
respects $\eta$. We use a closed term for its denotation when the
model is fixed. Term definitions with parameters denote capture-avoiding
abbreviations. We follow~\cite{Bar} for syntax.

Set
\[
 \K=\lambda x y.x,\qquad \KK=\lambda x y.y,\qquad
 \T=\lambda u v.u v,\qquad \W=\lambda u v.(u v)(u v).
\]
For an idempotent, four inequalities suffice to test the lower-bound
condition. Define
\[
 \cA=\{a\in D: aa=a,\quad a\le \I,\K,\T,\W\}.
\]
Here and below $a\le b,c$ abbreviates the conjunction $a\le b$ and
$a\le c$. The set $\cA$ is closed under directed suprema and contains
$\bot$, since $F(\bot)\le FG(\mathrm{const}_{\bot})=\mathrm{const}_{\bot}$.

\begin{lemma}\label{meet}
For $a\in\cA$ and $x\in D$,
\begin{equation}\label{eq:meet}
   ax=\max\{b\in\cA:b\le a,x\}.
\end{equation}
For every $f\in\End D$ one has
\begin{equation}\label{eq:adj}
   a\le G(f)\quad\Longleftrightarrow\quad F(a)\le f .
\end{equation}
If all free variables of $M$ have values above $a$, then
$a\le\den{M}_\rho$. Consequently $\cA$ is precisely the set of
idempotents below all closed-term values.
\end{lemma}

\begin{proof}
We have $ax\le\I x=x$ and $ax=aa x\le\K a x=a$. Also
$ax=aa x\le\W a x=(ax)(ax)$. The reverse inequality follows from
$ax\le\I$, so $ax\in\cA$. Any $b$ in the set on the right
of~\eqref{eq:meet} satisfies $b=bb\le ax$.
As $a=aa\le\T a=GF(a)$, monotonicity of $G$ gives the reverse
implication in~\eqref{eq:adj}. The forward implication follows by
applying $F$.

Induct on $M$, simultaneously for all $a\in\cA$. Variables satisfy
the hypothesis and application uses $aa=a$. For an abstraction with
body function $f$, consider any input $x$. All the old free variables
and the new input are above $ax\in\cA$. The induction hypothesis
therefore gives $ax\le f(x)$. Equation~\eqref{eq:adj} yields
$a\le G(f)$.
\end{proof}

For $P\subseteq\cA$ write $B_P$ for the set of its upper bounds
in $D$. It contains the values of closed terms and is closed under
application. If $F(a)\le f$ for every $a\in P$, then $f$ has a fixed
point in $B_P$. Indeed $G(f)\in B_P$ by~\eqref{eq:adj}. For
$\Y=\lambda f.(\lambda x.f(x x))(\lambda x.f(x x))$, both $\Y$ and
$G(f)$ belong to $B_P$, so $\Y G(f)\in B_P$ and
$\Y G(f)=f(\Y G(f))$.

\begin{lemma}\label{bounded}
If $P\subseteq\cA$ has an upper bound $b$ in $\cA$, it has a least
upper bound in $D$, and this least upper bound belongs to $\cA$.
\end{lemma}

\begin{proof}
Well-order $B_P$. For $x\in D$ let $t_x$ be the first $t$ in this
well-order for which $x\not\le t$, taking $t_x=b$ if all tests pass.
Define
\[
    f(x)=(b\,t_x)\,x
        =\max\{a\in\cA:a\le b,t_x,x\}.
\]
To check monotonicity take $x\le y$. If $x\le t_y$, then $f(x)$
lies below $b,t_y,y$, so $f(x)\le f(y)$. If $x\not\le t_y$, then
$t_x=t_y$, as all tests preceding $t_y$ pass for $y$ and hence for $x$.
For a directed set with supremum $y$, the first failed test at $y$,
if any, already fails on a cofinal part of the set. If none fails,
the default $b$ applies throughout. Thus on a cofinal part $t_x=t_y$,
and continuity follows from that of application by $b\,t_y$.

For $a\in P$ one has $ax\le b,t_x,x$ and hence $F(a)\le f$.
Take a fixed point $z\in B_P$ of $f$. Then $z\in\cA$ and $z\le t_z$.
There is no failed test at $z$, so $z$ is below every upper bound of
$P$ in $D$.
\end{proof}

\section{Compact generation from finite tests}

An element $k$ of a dcpo is \emph{compact} if $k\le\sup X$ for
a directed set $X$ implies $k\le x$ for some $x\in X$. Equivalently,
$\up k$ is Scott open. A dcpo is algebraic if the compact elements
below each point are directed with that point as their supremum.

Fix $p\in\cA$. By Lemma~\ref{bounded} the principal ideal
$H=\dn_{\cA}p$ is a complete lattice. Its binary meet is application
by~\eqref{eq:meet}. Inclusion $i:H\to D$ and $r:D\to H$, $r(t)=p t$,
are continuous and $ri=\id_H$. Indeed $H$ is closed under directed
suprema in $D$, and $p t$ is the greatest point of $H$ below $t$.
Define the continuous map
\[
 \Gamma:\End H\longrightarrow H,\qquad
 \Gamma(h)=r\bigl(G(i\circ h\circ r)\bigr).
\]
For $a\in H$ we have $at=a\meet r(t)$, by~\eqref{eq:meet}. Using
\eqref{eq:adj} and surjectivity of $r$ gives
\begin{equation}\label{eq:Gamma}
  a\le\Gamma(h)
   \quad\Longleftrightarrow\quad
  \text{for every }z\in H,\quad a\meet z\le h(z).
\end{equation}
Thus $\Gamma$ is right adjoint to $a\mapsto(z\mapsto a\meet z)$.
We use its continuity on the directed family of all finite sets
of tests. This family need not have a cofinal sequence.

\begin{lemma}\label{tests}
Let $H$ be a complete lattice in which meet with each fixed element is
continuous. Suppose a continuous $\Gamma:\End H\to H$ satisfies
\eqref{eq:Gamma}. Then $H$ is algebraic. If the top element of $H$
is compact, $H$ is finite.
\end{lemma}

\begin{proof}
Fix $x,q\in H$ with $x\not\le q$. We first find a compact $k\le x$
with $k\not\le q$. For every finite $E\subseteq H$, put
\[
 \begin{aligned}
 C_E&=\{t\le x:\ \text{for every }u\in E,\
               t\le u\text{ or } t\meet u\le q\},\\
 h_E(t)&=\begin{cases}
        q & t\in C_E,\\
        \top & t\notin C_E.
       \end{cases}
 \end{aligned}
\]
$C_E$ is Scott closed, being formed by finite unions and intersections
of Scott-closed sets. Thus $h_E$ is continuous. These maps increase
with $E$.

We claim that $x\meet\Gamma(h_E)\le q$. Otherwise start with
$t=x\meet\Gamma(h_E)\not\le q$ and process the elements $u$ of $E$
one at a time. If $t\meet u\not\le q$, replace $t$ by $t\meet u$.
If $t\meet u\le q$, leave $t$ unchanged. Each step preserves
$t\not\le q$ and passes the test for $u$. Earlier tests still pass
because their conditions are downward closed. At the end
$t\in C_E$ and $t\le\Gamma(h_E)$, so~\eqref{eq:Gamma} gives
$t\le h_E(t)=q$, a contradiction.

Let $h=\sup_E h_E$. Continuity of meet and of $\Gamma$ now gives
$x\meet\Gamma(h)\le q$. In particular $\Gamma(h)\ne\top$, so by
\eqref{eq:Gamma} there is a $k$ with $k\not\le h(k)$. Necessarily
$h(k)=q$ and $k\in C_E$ for every finite $E$. Hence $k\le x$,
$k\not\le q$, and the singleton tests give
\[
      \up k=\{u\in H:k\meet u\not\le q\}.
\]
This set is Scott open, proving compactness.

Taking $q$ to be the join of all compact elements below $x$ shows
that this join is $x$. Finite joins of compact elements are compact,
including the empty join. This proves algebraicity.

For each finite set $E$ of compact elements let
\[
       g_E(t)=\bigvee\{k\in E:k\le t\}.
\]
The tests $k\le t$ are Scott open, so $g_E$ is continuous and has
finite image. These maps increase to $\id_H$. By continuity and
\eqref{eq:Gamma}, $\sup_E\Gamma(g_E)=\Gamma(\id_H)=\top$. If the top
is compact, some $\Gamma(g_E)=\top$, forcing $g_E=\id_H$ by
\eqref{eq:Gamma}. Thus $H$ is finite.
\end{proof}

\begin{corollary}\label{Acpt}
The dcpo $\cA$ is algebraic. Its compact elements are precisely
the members of $\cA$ that are compact in $D$. Each of them has
a finite principal ideal in $\cA$.
\end{corollary}
\begin{proof}
A compact $k$ in $H=\dn_{\cA}p$ is compact in $D$. Indeed if
$k\le\sup X$ in $D$, with $X$ directed, then
$k\le r(\sup X)=\sup_{t\in X}r(t)$ in $H$. Hence $k\le r(t)\le t$
for some $t\in X$. Compactness in $D$ implies compactness in
$\cA$, which for elements of $H$ implies compactness in $H$,
since directed suprema agree. Apply Lemma~\ref{tests} to each
$H$, using its last assertion when $p$ is compact.
\end{proof}

\section{A greatest common idempotent}\label{greatest}

The obstruction to taking joins in $\cA$ is that two elements might
have no common upper bound in $\cA$, although every closed term is
an upper bound in $D$. We rule this out by considering all upper bounds
of a minimal such pair.

\begin{lemma}\label{bottom}
Let $X$ be a nonempty dcpo with continuous application. Suppose there
is a monotone $\ell:\End X\to X$ such that $\ell(f)y=f(y)$ for every $f$
and $y$. Then $X$ has a least element.
\end{lemma}
\begin{proof}
Every continuous $f:X\to X$ has a fixed point. Indeed,
$b=\ell(x\mapsto f(xx))$ satisfies $bb=f(bb)$.

\smallskip
\noindent\emph{A common upper bound implies a common lower bound.}
Suppose $c,d\le w$ have no common lower bound. By Zorn's lemma
choose a maximal set $S\subseteq X$ such that
\[
    ss=c\quad(s\in S),\qquad
    \dn s\cap\dn t=\varnothing\quad(s,t\in S,\ s\ne t).
\]
The empty set qualifies and the conditions persist under unions of
chains. The union $P=\bigcup_{s\in S}\dn s$ is Scott closed. In fact
a directed subset of $P$ lies in a single $\dn s$, since two elements
in distinct pieces cannot have an upper bound in $P$.

Define $h$ to be $d$ on $P$ and $w$ elsewhere, and put $y=\ell(h)$.
If $v\le y,s$ for some $s\in S$, then $vs\le ys=d$ and
$vs\le ss=c$, a contradiction. Thus $\dn y$ is disjoint from $P$.
Define $h'$ by changing $h$ to the constant $c$ on $\dn y$.
Both $h$ and $h'$ are continuous. They are constant on disjoint closed
lower sets and take the common upper bound $w$ outside their union.
Since $h'\le h$, we get
\[
          z=\ell(h')\le y,\qquad zz=h'(z)=c .
\]
We can now adjoin $z$ to $S$, contradicting maximality.

\smallskip
\noindent\emph{Every pair has a common lower bound.}
Having a common lower bound is an equivalence relation. For transitivity,
if $u\le x,y$ and $v\le y,z$, the first step gives a lower bound of
$u,v$ since both are below $y$. Comparable points are equivalent.
A map constant on each equivalence class is continuous, since a
directed set and its supremum belong to a single class. With two
distinct classes we could map one class to a point of the other and
its complement to a point of the first. This would be a continuous
map without a fixed point.

\smallskip
\noindent\emph{Every chain has a lower bound.}
Suppose a chain $C$ has none. Fix an auxiliary well-order of $C$.
Let $f(x)$ be the first $t\in C$ in this well-order with $x\not\le t$.
For $x\le y$ either $f(x)=f(y)$ or $x\le f(y)$. In the latter case
$f(x)\le f(y)$ by the chain property and $x\not\le f(x)$. At a
directed supremum $y$ the first failed test is already the first
failed test on a cofinal part of the directed set. Thus $f$ is
continuous, contradicting the fixed-point property.

Zorn's lemma now gives a minimal element. It is least because every
pair has a common lower bound.
\end{proof}

\begin{proposition}\label{topA}
The set $\cA$ has a greatest element.
\end{proposition}
\begin{proof}
Call a point compact here if it is compact in $D$. Suppose two
compact members of $\cA$ have no common upper bound in $\cA$.
By Corollary~\ref{Acpt} their principal ideals in $\cA$ are finite
and consist of compact points. In the product of the two ideals
choose a minimal pair $(p,q)$ with no upper bound in $\cA$.

The set $B=\up p\cap\up q$ in $D$ is Scott open by compactness.
It contains all closed-term values and is closed under application.
As an upper set it is itself a dcpo. For $x\notin B$ the pair
$(px,qx)$ is below $(p,q)$ and differs from it, since both entries
are below $x$.
By minimality and Lemma~\ref{bounded}, $px\vee qx$ exists in $D$
and belongs to $\cA$.

For an arbitrary continuous $h:B\to B$, put
\[
  \widehat h(x)=
  \begin{cases}
       h(x),& x\in B,\\
       px\vee qx,& x\notin B .
  \end{cases}
\]
Every point of $B$ dominates the join in the second line, which
gives monotonicity across the two cases. A directed set with supremum
in $B$ has a cofinal part in $B$. For a directed set with supremum
outside $B$, an upper bound of the values in the second line bounds
the two families of application values separately, hence also their
suprema. These observations prove continuity of $\widehat h$.

Since $F(p),F(q)\le\widehat h$, equation~\eqref{eq:adj} places
$G(\widehat h)$ in $B$. Its application on $B$ is exactly $h$.
The choice $h\mapsto G(\widehat h)$ is monotone, since the second
clause of the extension is independent of $h$.
Lemma~\ref{bottom} gives a least point $z$ of $B$. We have
$z\le\I,\K,\T,\W$, while $zz\in B$ gives
$z\le zz$. Then $zz\le\I z=z$, so $z\in\cA$, a contradiction.

It follows that any two compact elements of $\cA$ have an upper bound
in $\cA$. Their join exists by Lemma~\ref{bounded} and is compact,
as a directed family eventually dominates both elements if its
supremum does. The compact elements of $\cA$ thus form a directed
set containing $\bot$. Its supremum dominates all of $\cA$ by
Corollary~\ref{Acpt}.
\end{proof}

\section{Continuous truncation and a least closed term}\label{witness}

In each model put $a=\max\cA$ by Proposition~\ref{topA}.
Lemma~\ref{meet} gives
\begin{equation}\label{eq:absorb}
          ax\le a,x,\qquad ax=a\text{ if }a\le x,\qquad
          ax=x\text{ if }x\in\cA .
\end{equation}
Our first use of truncation will be to make $a$ definable by
a single closed term independent of the model.

\subsection{Numerals for measuring depth}

We use a second numeral system $d_j$ for recursion depth, keeping
$c_n$ for ordinary numerical data. Put
\[
\begin{aligned}
 A_0&=\lambda u v w.\K,& B_0&=\lambda u v.\KK,& C&=\lambda u v w.wv,\\
 d_0&=\lambda x.x A_0 B_0,&
 d_{j+1}&=\sigma(d_j),& \sigma(d)&=\lambda x.x C d .
\end{aligned}
\]
Here $\sigma$ abbreviates the displayed syntax, with $x$ fresh.
All $d_j$ are closed $\beta\eta$-normal forms. They compare by
application. Indeed,
\[
\begin{aligned}
 d_0 d_0 &\red A_0 A_0 B_0 B_0\red\K,\\
 d_{j+1}d_0&\red C A_0 B_0 d_j\red d_j B_0\red\KK,\\
 d_{j+1}d_{i+1}&\red C C d_i d_j\red d_j d_i .
\end{aligned}
\]
Thus $d_i d_i\red\K$, and $d_j d_i\red\KK$ for $j>i$.

\begin{lemma}[Tail truncation]\label{cuts}
Let $g$ be the denotation of a closed abstraction such that
\begin{equation}\label{eq:guard}
  g d_j=\I\quad(j\in\nat),\qquad
  y y\le\K,\KK\quad\Longrightarrow\quad g y\in\cA .
\end{equation}
There is an increasing sequence in $D$ with supremum $g$ such that
\begin{equation}\label{eq:cut}
          g_i d_j\le\I\quad\text{for all }i,j,\qquad
          g_i d_j=a\quad\text{for }j\ge i .
\end{equation}
\end{lemma}
\begin{proof}
Let $D_i$ be the Scott closure of $\{d_j:j\ge i\}$.
A continuous observation bounded above on a set has the same
upper bound on its Scott closure, by taking the inverse image of a
principal lower set. Take $y\in\bigcap_i D_i$. Self-application
on $D_0$ gives $y y\le\K$. For each $k$, membership in $D_{k+1}$
gives $y d_k\le\KK$. Now use $t\mapsto y t$ on $D_0$ to get
$y y\le\KK$. Thus $g y\in\cA$.

Put
\[
      f_i(y)=
      \begin{cases}
           a(g y),& y\in D_i,\\
           g y,& y\notin D_i .
      \end{cases}
\]
As $a t\le t$ and $D_i$ is a lower set, $f_i$ is monotone.
If a directed supremum is in $D_i$ the first clause applies
throughout the directed set. Otherwise the second applies on
a cofinal part. Thus $f_i$ is continuous. These maps increase
as $D_i$ decreases. On the intersection, $a(g y)=g y$
by~\eqref{eq:absorb}. At every other input the second clause
eventually applies. Thus $\sup_i f_i=F(g)$, and $g_i=G(f_i)$
satisfies
\[
                     \sup_i g_i=GF(g)=g .
\]
The last equality uses $g\in\operatorname{im}G$, so it holds
also in nonextensional models. On $d_j$ the two clauses return
$a\I=a$ and $\I$, with the first applying whenever $j\ge i$.
\end{proof}

\subsection{Two guards}

If $z\le\K,\KK$ then $zuv\le u,v$. We exploit this to impose
all four bounds defining $\cA$ as well as idempotence.
First put
\[
 \begin{aligned}
 B_z &=\lambda t.z\,\I\,(z\,\K\,(z\,\T\,(z\,\W\,((t t)(t t))))),\\
 R&=\lambda z.B_z B_z,\qquad g=\lambda y.R(y y).
 \end{aligned}
\]
Since $R\K\red\I$, we have $g d_j\red\I$.
For $z\le\K,\KK$, putting $b=Rz$ gives
\[
      b=z\,\I\,(z\,\K\,(z\,\T\,(z\,\W\,(bb))))
           \le \I,\K,\T,\W,bb .
\]
Since $b\le\I$, also $bb\le b$, so $b\in\cA$.
Thus $g$ satisfies~\eqref{eq:guard}.

The recursion in Section~\ref{kernels} will require the guard
itself to be $\beta\eta$-normal. In particular, we must hide
both the self-application $B_zB_z$ and the $\eta$-redex in $\T$.
Define the following abbreviations by direct insertion, with fresh
bound variables.
\begin{equation}\label{eq:gamma}
 \begin{aligned}
   \T_z&=\lambda u v.z(u v)(u v),&
   Q_z(t)&=z\,t\,t\,t,\\
   D_z&=\lambda t.z\,\I\,\bigl(z\,\K\,\bigl(z\,\T_z\,
           \bigl(z\,\W\,(Q_z(t)Q_z(t))\bigr)\bigr)\bigr),\\
   p_z&=Q_z(D_z),&
   \gamma&=\lambda y.p_{y y}.
 \end{aligned}
\end{equation}

\begin{lemma}\label{normal-guard}
The closed abstraction $\gamma$ is $\beta\eta$-normal,
$\gamma d_j\red\I$ for all $j$, and its denotation satisfies
\eqref{eq:guard}.
\end{lemma}
\begin{proof}
After insertion of $y y$ for $z$ each new application has a variable
head, and no new abstraction ends in an argument eligible for
$\eta$-contraction. On a clock numeral we get
$\gamma d_j\red p_{\K}\red D_{\K}D_{\K}\red\I$.
If $z\le\K,\KK$, then $\T_z\le\T$ by monotonicity of abstraction
applied twice to $z(u v)(u v)\le u v$. Also $z D_z D_z\le D_z$,
so
\[
   p_z\le D_z D_z
      = z\,\I\,\bigl(z\,\K\,\bigl(z\,\T_z\,
           \bigl(z\,\W\,(p_z p_z)\bigr)\bigr)\bigr)
      \le \I,\K,\T_z,\W,p_z p_z .
\]
The bound $p_z\le\I$ gives $p_z p_z\le p_z$, whence $p_z\in\cA$.
\end{proof}

\subsection{The least closed-term value}

Use the first guard $g$ and the successor term $\J=\lambda n x.x C n$.
For a parameter $f$ put
\begin{equation}\label{eq:witness}
    P_f=\lambda r n.f n\,(r r(\J n)),\qquad
    Z_j(f)=P_f P_f d_j,\qquad U=Z_0(g)\K .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{main}]
Each $Z_j$ is continuous in $f\in D$, with
$Z_j(f)=f d_j(Z_{j+1}(f))$. Take $g_i$ as in~\eqref{eq:cut}.
At depth $i$ we get $Z_i(g_i)=a(Z_{i+1}(g_i))\le a$.
Since $g_i d_j\le\I$ at every earlier depth,
$Z_j(g_i)\le Z_{j+1}(g_i)$ there. Consequently
\[
            Z_0(g)=\sup_i Z_0(g_i)\le a .
\]
The term $Z_0(g)$ is closed, giving the reverse inequality.
Equation~\eqref{eq:absorb} gives $U=a$ and $UM=a$ for $M$ closed.

For the syntactic claim, recall that weak head reduction contracts
the first redex on the left spine and stops at an abstraction or
a variable head. Let $m_i=\J^i d_0$, leaving the successor
applications unevaluated. Weak head reduction takes
$P_g P_g m_i$ in a positive finite number of steps to
$P_g P_g m_{i+1}$. In fact the first two steps give
$g m_i(P_g P_g m_{i+1})$. Since $g m_i\red\I$, normal order reduces
$g m_i x$ to the fresh variable $x$ using only weak head steps.
Substitute the next call for $x$. This gives an infinite weak head
computation from $Z_0(g)$. By standardization~\cite[\S11.4]{Bar}, $Z_0(g)$ has no reduct
beginning with an abstraction.

The absence of a weak head normal form is preserved by both
$\beta$- and $\eta$-contraction. For $\beta$ this follows from
standardization. For $\eta$, take a weak head computation ending
in an abstraction and insert one $\eta$-expansion in the starting
term. Follow the computation, copying or erasing the marked expansion
under substitution. Whenever a marked $\lambda x.Mx$ reaches the
head with an argument $N$, one extra step gives $MN$. Without an
argument it is already an abstraction. Between simulated steps
each extra step removes a mark, so the expanded term also reaches
an abstraction.

It follows that every $\beta\eta$-reduct of $Z_0(g)\K$ retains the
last argument $\K$, and every reduct of $(Z_0(g)\K)\I$ retains $\I$.
Indeed neither outer application can become a redex, and the two
arguments are normal. Thus $U$ has no weak head normal form and
Church--Rosser for $\beta\eta$ gives $U\ne_{\beta\eta}U\I$.
\end{proof}

\subsection{From representability to continuous abstraction}

Problem~22 describes continuous completeness by requiring every
continuous self-map to have a representative. We show directly why
this formulation gives the same conclusion.

\begin{proposition}\label{rep}
Let $D$ be a nonempty dcpo carrying a $\lambda$-model with continuous
application. If every continuous self-map of $D$ is of the form
$y\mapsto xy$, then $D$ has a least element and admits continuous
maps $F,G$ as in Theorem~\ref{main}, inducing the given interpretation.
\end{proposition}

\begin{proof}
Write $F(x)(y)=xy$. This is a continuous map into the function
space. We use the usual abstraction condition on a $\lambda$-model.
If two bodies, possibly in different environments, induce the same
function of the bound variable, their abstractions have the same
value. In combinatory form the Meyer--Scott condition says that
$F(x)=F(y)$ implies $\T x=\T y$~\cite[Definition~2.3.6]{Car}.
Thus
\[
                  G(f)=\T x \qquad\text{for any }x\text{ with }F(x)=f
\]
is well-defined. The $\beta$ law gives $FG=\id$. Also
$\T c=c$ for every abstraction value $c$, by $\beta$-conversion
and renaming of the bound variable. Hence $G$ gives the original
abstraction clause.

To prove monotonicity suppose $f\le g$. If there are no strictly
comparable points in $D$, then $f=g$. Otherwise choose $u_0<u_1$.
Let $P=\lambda u v s.s u v$. The continuous map
\[
         w\longmapsto
          \begin{cases}
            f(w\KK),&w\K\le u_0,\\
            g(w\KK),&w\K\not\le u_0
          \end{cases}
\]
has a representative $h$. Here monotonicity uses $f\le g$ and the
second case is Scott open, so at any directed supremum the selected
clause applies on a cofinal part. With
$Q=\lambda z u v.z(Pu v)$ we obtain
\[
  F(Q h u_0)=f,\qquad F(Q h u_1)=g.
\]
It follows that $G(f)=\T(Q h u_0)\le\T(Q h u_1)=G(g)$.

For a directed family $(f_i)$ put $x=\sup_i G(f_i)$.
Then $F(x)=\sup_i f_i$ and
\[
      G(\sup_i f_i)=\T x=\sup_i \T(G(f_i))=\sup_i G(f_i).
\]
This proves continuity of $G$. Lemma~\ref{bottom} supplies the
least element.
\end{proof}

\section{The omega rule and the upper bound}\label{omega}

We first give a closed presentation of $\Ho$. It will be useful
both for the complexity upper bound and for proving the invariance
of a test on closed terms.

\subsection{Closed equations}

A context is a term with a distinguished hole symbol which can occur
any finite number of times. It is closed if it has no free variables.
Let $H$ be the least equivalence on closed terms containing the closed
instances of root $\beta$-contraction and all pairs of closed
unsolvables, stable under closed contexts, and closed under $(\omega)$
for closed functions. A root instance has the form
$(\lambda x.B)A=B[A/x]$ with the application closed.

\begin{lemma}\label{closed}
On closed terms $H$ coincides with $\Ho$. For terms $P,Q$ with
free variables among $\vec x=x_1,\ldots,x_k$, let $\tau$ range
over closing substitutions. Then
\begin{equation}\label{eq:close}
 P\ew Q
 \quad\Longleftrightarrow\quad
 (\lambda\vec x.P)\ H\ (\lambda\vec x.Q)
 \quad\Longleftrightarrow\quad
 \forall\tau\ (P\tau\ H\ Q\tau).
\end{equation}
The same theory results if $(\omega)$ is allowed only for closed
functions.
\end{lemma}
\begin{proof}
Testing all closing substitutions gives a congruence. Application
uses closed contexts. For abstraction, fix the other variables
and apply both abstractions to an arbitrary closed argument. Root
$\beta$ and the hypothesis for the extended substitution give the
premise of $(\omega)$. The relation contains $\beta$ and is sensible,
since unsolvability is preserved by substitution. Indeed a terminating
head computation after substitution gives one
before substitution. Follow the computation up to its first demand
for the head of a substituted variable, at which point the original
head is already a variable. If there is no such demand, the original
computation reaches the same head. The congruence satisfies
$(\omega)$ on arbitrary terms by working at each closing
substitution, and restricts to $H$ on closed terms.

Conversely every generating rule of $H$ holds in the theory with
$(\omega)$ restricted to closed functions. From the last assertion
in~\eqref{eq:close}, abstraction in the congruence just proved gives
the middle one. Applying the resulting closed equation to $\vec x$
and using $\beta$ gives the first assertion even with the restricted
rule.
\end{proof}

In particular $H$ contains all closed instances of $\beta\eta$-conversion.
For $\eta$ apply $\lambda x.Mx$ and $M$ to each closed argument,
with $x$ fresh. Below we write $\ew$ also for $H$ and
$\bred$ for reduction by zero or more $\beta$- or $\eta$-steps.

\subsection{Coding and the tree normal form}

We use a primitive recursive pairing with primitive recursive
projections, given by
\[
     \pair{i}{j}=
        \begin{cases}
            j^2+i,&i<j,\\
            i^2+i+j,&i\ge j.
        \end{cases}
\]
The inverse uses the integer square root and the remainder.
Use code zero for the empty list and $1+\pair{i}{s}$ for a list
with first element $i$ and tail of code $s$. Write $\code P$ for
the code of a de Bruijn term. The hole has code zero, variable
$i$ has code $3i+1$, and the constructors have codes
\[
   \code{\lambda.P}=3\code P+2,\qquad
   \code{P Q}=3\pair{\code P}{\code Q}+3 .
\]
An equation is coded by pairing. The word problems exclude terms
containing holes and, for the closed version, terms with free
variables. Subterms have smaller codes, so decoding, scope tests,
renaming, substitution and filling holes are primitive recursive
by course-of-values recursion.

A set $E\subseteq\nat$ is lightface $\pione$ if
$e\in E\iff\forall X\subseteq\nat\ \varphi(e,X)$ for an arithmetical
matrix. We recall the tree normal form
\begin{equation}\label{eq:kleene}
    e\in E\quad\Longleftrightarrow\quad
    \forall h\in\nat^\nat\ \exists m\in\nat\
                  \rho(e,h{\upharpoonright}m)
\end{equation}
with $\rho$ primitive recursive on numbers and finite lists.
Here $h{\upharpoonright}m$ starts at $h(0)$ and has length $m$.

For completeness, encode a subset as the zero set of a function,
and a function as its graph, whose functionality and totality
are arithmetical. Thus either kind of universal quantifier may
be used. In one direction, the finite prefix test in~\eqref{eq:kleene}
has an arithmetical definition using the graph of $h$.
For the other direction, encode a counterexample to the universal
formula by a function $h$. Its rows, indexed by pairing, give the
input function, a truth value for each subformula at every numerical
assignment, and a witness at every existential formula marked true.
Use negation, conjunction and existential quantification as primitives.
Check atoms and Boolean operations directly. For
$\exists j\,\chi(\vec x,j)$, test at every assignment and each $j$
that truth of $\chi(\vec x,j)$ implies truth of the existential,
and that a true existential with recorded witness $j$ has
$\chi(\vec x,j)$ true. Finally require the original matrix to be
false at $e$. Every counterexample admits such a table, and any
table passing all tests describes a counterexample by induction on
the formula. Each test has a primitive recursive bound on the
positions it reads, since the candidate witness $j$ occurs in
the index of the test. Take $\rho(e,s)$ to mean that one of the
first $|s|$ tests with all positions in $s$ fails. Any failure
eventually appears, proving~\eqref{eq:kleene}.

\begin{proposition}\label{upper}
Both word problems of Theorem~\ref{barendregt} are $\pione$.
So is $\{n:P_n\ew Q_n\}$ for primitive recursive sequences
of closed terms.
\end{proposition}
\begin{proof}
For a set of codes of closed equations, containing the generators
and being closed under the rules for $H$ are arithmetical conditions.
In particular solvability is expressed by the existence of a
finite reduction to a head normal form, and $(\omega)$ uses a
number quantifier over codes of closed arguments. An equation is
in $H$ precisely when it belongs to every set satisfying these
conditions. This gives the upper bound for closed terms and for
primitive recursive instances. For open equations use
Lemma~\ref{closed} with $\code P+\code Q$ leading abstractions,
which suffice to bind every free index.
\end{proof}

\section{Normal terms for running a tree program}\label{kernels}

We now give the reduction used in both
Theorems~\ref{joint} and~\ref{barendregt}. It uses two kinds of
states, a reference state and a state indexed by a node of a
tree. Both expose the same binary branch. An infinite path will
be detected by the syntax of the next recursive call.

\subsection{Tree programs}

A program $p$ specifies a predicate $\li_p(s)$ and a transition
$s*_p n$ on natural numbers, with closed combinatory terms $T_p,A_p$
satisfying
\[
  T_p c_s\red
  \begin{cases}\K,&\li_p(s),\\\KK,&\text{otherwise},\end{cases}
  \qquad
  A_p c_s c_n\red c_{s*_p n}.
\]
When the program is clear we write $s*n$. An infinite path from
$s$ consists of $s_0=s,s_1,\ldots$ and digits $m_k$ with
$\li_p(s_k)$ and $s_{k+1}=s_k*_p m_k$ for all $k$.
Write $\barp_p(s)$ for the absence of such a path. It is the
predicate generated inductively by
\[
       \frac{\li_p(s)\ \Longrightarrow\
                 \forall n\ \barp_p(s*_p n)}{\barp_p(s)} .
\]
Indeed an infinite path precludes membership by induction,
and from a state outside the generated set one can repeatedly
choose a successor outside it. The reference program $b$ is
everywhere live with all transitions returning zero.
Take $T_b=\K\K$ and $A_b=\K(\K\K)$.

For $E$ as in~\eqref{eq:kleene}, we may arrange that
$\rho(e,[])$ is false for every $e$. Replace $\rho$ by the test
that the list is nonempty and its tail passes the original test.
This preserves~\eqref{eq:kleene}, since dropping the first
digit maps the space of infinite sequences onto itself.
With such a test put
\begin{equation}\label{eq:tree}
 \begin{aligned}
 s(e,l)&=\pair{e}{\code l},& r_e&=s(e,[]) = e(e+1),\\
 \li_p(s(e,l))&\iff\neg\rho(e,l),&
 s(e,l)*_p n&=s(e,l^\frown n),
 \end{aligned}
\end{equation}
where $l^\frown n$ appends one digit. It follows that
\begin{equation}\label{eq:bar}
                       e\in E\quad\Longleftrightarrow\quad\barp_p(r_e).
\end{equation}
Every root $r_e$ is live. We follow transitions only from live
nodes, so $\rho$ may be arbitrary on continuations of a successful test.

For clarity, the combinatory programs use $\I,\K$ and
$\term S=\lambda xyz.xz(yz)$. They exist for~\eqref{eq:tree}
because both numerical operations are primitive recursive.
Here are details for our numerals. Bracket abstraction eliminates
a bound variable $x$ by replacing $x$ with $\I$, a constant or
other variable $u$ with $\K u$, and an application with $\term S$
applied to the two abstractions. An induction gives reduction
to the substituted body upon application. This handles zero
($c_0=\K$), projections and composition. For successor abstract
$x$ in $\K(\term S\I(\K x))$, which at $x=c_n$ reduces to $c_{n+1}$.
Given terms $A,B$ for the base and step functions of a primitive
recursion, use $Q Q$, where $Q$ is the bracket abstraction of
\[
     \lambda q j\,\vec x.\,
      j\,(A\vec x)\,(\lambda k.B\,k\,(q q k\,\vec x)\,\vec x).
\]
At $c_0$ we get the base case and at $c_{n+1}$ the step with
predecessor $c_n$, so induction gives the required reductions.
For the test use a function returning zero on live states and
one otherwise, then apply its numeral to $\K$ and $\K(\K\I)$.

\subsection{The branching operation}

Write $\Delta=\lambda x.xx$, $\Omega=\Delta\Delta$, and
$[L,R]=\lambda z.z L R$ with $z$ fresh. Our binary operation is
\begin{equation}\label{eq:branch}
              \Phi(L,R)=\lambda y.[L,\,y(R(y\Omega))] .
\end{equation}
The variable $y$ is fresh for the two slots. The left slot
selects a child. The right advances to the next child, passing
$y\Omega$ as the new selector. For a fixed closed selector
this process eventually reaches an unsolvable selector. For a
specified digit $m$ we will instead choose a selector that can
take exactly the required $m$ right turns before a left turn.

Here is the intended computation with the depth guard reduced
to the identity. Write $P_j(s,n)$ for a state at depth $j$
examining child $n$ of $s$, and $B_{j,0}$ for the reference
state at that depth. We want
\[
 P_j(s,n)\red
 \begin{cases}
  \Phi\bigl(P_{j+1}(s*n,0),P_{j+1}(s,n+1)\bigr), & \li_p(s),\\
  B_{j,0}, & \text{otherwise}.
 \end{cases}
\]
The outer test chooses between branching and exit. Inside the
branch, a second test delays the pair until the node numeral is
available. Both recursive calls must survive literally for the
marking argument in Lemma~\ref{marker}.
To write normal forms, abbreviate
\[
  \gate_s=s\I\KK,\qquad \Omega_s=\gate_s\Delta\Delta,\qquad
  S(n)=\lambda z v.v n .
\]
Write $[P]_s$ for the result of leaving the three basic combinators
unchanged and replacing each application $A B$ recursively by
$\gate_s[A]_s[B]_s$. For a variable $s$, each $[P]_s$ is
$\beta\eta$-normal. Since $\gate_{c_j}\red\I$, we have
$[P]_{c_j}\red P$ and $\Omega_{c_j}\red\Omega$.
Here and in the definitions below $s,n$ in a term stand for
bound variables. All abbreviations are inlined.

For $i=0,1$ use an auxiliary combinator $W_i^p$. In the scope of
$u,s,n,y$ set
\[
\begin{aligned}
 L_p&=u u\,(\gate_s[A_p]_s\,s\,n)\,c_0,\\
 R_y&=y\bigl(u u\,s\,S(n)\,(y\Omega_s)\bigr),\\
 W_i^p&=\lambda u s n y.\,
   \gate_s\KK c_i\,
   \bigl(\gate_s[T_p]_s\,s\,[L_p,R_y]\,\Omega_s\bigr).
\end{aligned}
\]
For every closed $X$ and live $s$,
\begin{equation}\label{eq:aux}
     W_i^p\,(\lambda w.X)\,c_s\,c_n
              \red \Phi(X c_{s*n} c_0,\ X c_s c_{n+1}) .
\end{equation}
Indeed $\gate_{c_s}\KK c_i\red\I$, the test selects the pair,
and the self-application of $\lambda w.X$ reduces to $X$.
The two slots can be left exactly as displayed, with no
reduction in $X$.

\subsection{The recursive kernels}

The five arguments $u,f,d,s,n$ are the kernel itself, a guard,
the current depth, a node and the current child index.
The following abbreviations are in the scope of these arguments.
The tag $\tau$ will be a numeral or a fresh variable.
\begin{equation}\label{eq:kernels}
\begin{aligned}
  E_i^p&=\gate_s W_i^p\,(\lambda w.u u f\,\sigma(d))\,s\,n,\\
  V&=\lambda u f d s n.\,f d\,E_0^b,\\
  J_p&=\gate_s[T_p]_s\,s\,E_1^p\,
                       (\gate_s V V f d c_0 c_0),\\
  U_p(\tau)&=\lambda u f d s n.\,f d\,(\gate_s\KK\,\tau\,J_p).
\end{aligned}
\end{equation}
The inner $W_i^p$ has its own binders. At a live node
\eqref{eq:aux} passes the advanced clock to both recursive
calls. At any other node the outer test in $J_p$ switches
directly to the reference at the current depth. The tag is
discarded in the computation, but it distinguishes the kernels
as pieces of syntax.

For fixed $p$ and numerical tag $t$, put $U_p^t=U_p(c_t)$ and
define the reference and input states
\begin{equation}\label{eq:states}
\begin{aligned}
       B_{j,n}(f)&=V V f d_j c_0 c_n,\\
       P_j^{p,t}(s,n;f)&=U_p^t U_p^t f d_j c_s c_n .
\end{aligned}
\end{equation}
We omit $p,t$ when they stay fixed. Omitting $f$ means taking
$f=\gamma$ of~\eqref{eq:gamma}. Our fixed reference term is
$B_*=B_{0,0}$.

\begin{lemma}\label{unfold}
The terms $V$ and $U_p^t$ are distinct closed $\beta\eta$-normal
abstractions, and the $U_p^t$ for fixed $p$ are pairwise distinct.
At $f=\gamma$ the only $\beta\eta$-redex in each state is the
displayed self-application. For any closed $f$, including a fresh
constant, the following reductions hold.
\begin{align}
 B_{j,n}(f)&\red f d_j\,
     \Phi\bigl(B_{j+1,0}(f),B_{j+1,n+1}(f)\bigr),\label{eq:ref}\\
 P_j(s,n;f)&\red f d_j\,
    \Phi\bigl(P_{j+1}(s*n,0;f),P_{j+1}(s,n+1;f)\bigr)
           &&\text{if }\li_p(s),\label{eq:active}\\
 P_j(s,n;f)&\red f d_j\, B_{j,0}(f)
           &&\text{otherwise}.\label{eq:exit}
\end{align}
After the first contraction of the self-application, these reductions
work with its recursive occurrence replaced throughout by a fresh
constant.
\end{lemma}
\begin{proof}
In $W_i^p$ all computational applications have variable heads,
including the ones producing $\Omega_s$ and the child index.
The pair ends in $R_y$, and the body under $y$ ends in an
application. In~\eqref{eq:kernels} the occurrences of $W_i^p$ and
$V$ in function position are delayed by $\gate_s$. The abstraction
over $w$ ends in $\sigma(d)$ and the body under $n$ ends in an
application. Inspection of the remaining abstractions gives
$\beta\eta$-normality, also with a variable tag. The last argument
of $E_0^b$ is $n$, whereas that of $\gate_s\KK\,\tau\,J_p$
is an application, and the position of $\tau$ recovers the tag.
This proves distinctness. All other arguments in~\eqref{eq:states}
at $f=\gamma$ are normal by Lemma~\ref{normal-guard} and the
numeral definitions.

Contract $V V$ or $U_p^t U_p^t$ once. Write $X$ for the resulting
copy of $u u$ in $E_i^p$. The four remaining arguments expose the
outer $f d_j$. The term $E_i^p$ now reduces at a live node by
\eqref{eq:aux} with $X f d_{j+1}$ in place of $X$. This gives
\eqref{eq:ref} for the reference program. In the other case
$\gate_{c_s}\KK c_t\red\I$, so the test in $J_p$ selects this
same computation for program $p$ or the delayed reference,
giving~\eqref{eq:active} or~\eqref{eq:exit}. No step inspected $X$.
\end{proof}

\subsection{Selecting the state with one numeral}

Let $M_\times$ be an $\term S\K\I$ program for multiplication.
Abbreviate, again by direct insertion,
\[
   L(x,t)=\gate_x[M_\times]_x\,t\,x,\qquad
   C(x,W,s)=\gate_x W W\gamma d_0 s c_0 .
\]
Define
\begin{equation}\label{eq:psi}
   \Psi_p=\lambda x.x\,C(x,V,c_0)\,
                 \bigl(\lambda t.C(x,U_p(t),L(x,t))\bigr).
\end{equation}
The variable $t$ occupies the tag position in the kernel, and
$\gate_x$ delays both self-applications and the multiplication.
Thus $\Psi_p$ is a closed $\beta\eta$-normal abstraction.
The selector $c_0$ chooses the first arm. The selector $c_{e+1}$
applies the second arm to $c_e$, giving both the tag and the
first argument to the multiplication. Since
$L(c_{e+1},c_e)\red c_{e(e+1)}$, we get
\begin{equation}\label{eq:outputs}
       \Psi_p c_0\red B_*,
       \qquad
       \Psi_p c_{e+1}\red P_0^{p,e}(r_e,0).
\end{equation}
This implements the paired initial state of~\eqref{eq:tree}
without putting the input number in the program.

\section{A common denotation and common observations}\label{common}

Let $\calF$ consist of all the states in~\eqref{eq:states}
at $f=\gamma$, ranging over all programs, tags, depths, nodes
and counters. Two features of the construction will serve
different purposes. The depth guard determines the denotations.
After it reduces to the identity, all states have the same
branching operation and differ only in the choice of successors.

\begin{proposition}\label{scott}
In every Scott model all members of $\calF$ have the same value.
It is the least fixed point above $a=\den U$ of the map
$h(x)=\Phi(x,x)$, where $\Phi$ is interpreted by assigning the two
slots in~\eqref{eq:branch} their respective values.
\end{proposition}
\begin{proof}
The operation $\Phi$ is continuous in both slots together, and
maps $(\up a)^2$ into $\up a$ by Lemma~\ref{meet}. Thus the
iterates $h^m(a)$ increase and $w=\sup_m h^m(a)$ is the least
fixed point of $h$ above $a$.

Write $X_{j,q}(f)$ for a state at depth $j$ with the remaining
indices and the kind of state recorded in $q$, now interpreted
with parameter $f\in D$. This is continuous in $f$. By applying
Lemma~\ref{unfold} with a fresh constant interpreted by $f$, we
get, for some successors $l,r$ and $k\in\{1,2\}$,
\begin{equation}\label{eq:unfold-sem}
   X_{j,q}(f)=
       (x\mapsto f d_j x)^k
            \bigl(\Phi(X_{j+1,l}(f),X_{j+1,r}(f))\bigr).
\end{equation}
In the exit case, expand $B_{j,0}(f)$ once after~\eqref{eq:exit}.
Both guards are at depth $j$, so $k=2$. In all other cases $k=1$.

At $f=\gamma$ both possible powers act as the identity. Every state
is then closed and has value at least $a$. Applying~\eqref{eq:unfold-sem}
inductively gives $X_{j,q}(\gamma)\ge h^m(a)$ for all $m$, uniformly
in $j,q$. For the reverse inequality, take $\gamma_i$ from
Lemmas~\ref{cuts} and~\ref{normal-guard}. At depths $j\ge i$ the
outer guard bounds the value by $a$ by~\eqref{eq:absorb}. At earlier
depths $\gamma_i d_j\le\I$, so the guard can only decrease its
argument. Induction backwards gives
\[
               X_{j,q}(\gamma_i)\le h^{\max(i-j,0)}(a).
\]
Taking the supremum over $i$ gives $X_{j,q}(\gamma)\le w$.
\end{proof}

\begin{proposition}\label{bohm}
All members of $\calF$ have the same B\"ohm tree.
\end{proposition}
\begin{proof}
Every $P\in\calF$ satisfies
\begin{equation}\label{eq:split}
                  P\red\Phi(L,R),\qquad L,R\in\calF ,
\end{equation}
by Lemma~\ref{unfold}, expanding the reference once after an exit.
In particular every state is solvable.

Recall that a head normal form $\lambda\vec x.y Q_1\cdots Q_d$
gives a root labelled by the binders, head variable and arity,
with subtrees $\BT(Q_i)$. Absence of a head normal form gives
$\bot$. The finite-address observations are independent of the
head normal form chosen, by confluence of $\beta$ and preservation
of the head and arity under reduction of a head normal form.

Relate identical terms, all pairs of members of $\calF$, and the pairs
\[
      (R A,R'A),\qquad
      \bigl(A(R(A\Omega)),A(R'(A\Omega))\bigr),
\]
where $R,R'\in\calF$ and $A$ is any variable applied to a finite
list of arguments. A pair in $\calF$ has matching roots
$\lambda yz.z$ by~\eqref{eq:split}. Its left children are in
$\calF$ and its right children give the second displayed kind
with $A=y$. The first displayed kind exposes a single binder
and has related children in the same way. In the second kind
the head and original arguments of $A$ agree, and the last
children are of the first kind with $A\Omega$ in place of $A$.
Induction on the address length proves the assertion.
\end{proof}

\begin{proposition}\label{context}
For $M,N\in\calF$, every context $C$ and every $\beta$-normal $B$,
\[
                  C[M]\red B\quad\Longleftrightarrow\quad C[N]\red B .
\]
\end{proposition}
\begin{proof}
We give a direct proof that also handles open contexts. Write
$\parred_\beta$ for one parallel $\beta$-step. It permits variables
to stand still, acts componentwise on applications and abstractions,
and permits
\[
     (\lambda x.P)Q\parred_\beta P'[Q'/x]
       \quad\text{if }P\parred_\beta P',\ Q\parred_\beta Q'.
\]
It is reflexive, with transitive closure $\red$, and has the
one-step diamond property. Indeed it commutes with simultaneous
parallel substitution by induction on the rules. In a fork, join
the component steps by induction on the source. When just one
side contracts the root, the other retains the abstraction and
can contract the root at the next step, meeting the first by
parallel substitution. The case of two root contractions uses
the same substitution property.

Let $P\sim Q$ mean that the terms have the same syntax except
that at corresponding positions one may insert arbitrary pairs
from $\calF$. This relation is stable under pointwise related
substitutions, since the inserted terms are closed. We claim
\[
  P\sim Q,\quad P\parred_\beta P'
       \quad\Longrightarrow\quad
  \exists P'',Q''\quad P'\red P'',\quad Q\red Q'',\quad P''\sim Q''.
\]
Argue by induction on the parallel step. At a replaced position
the only options are to stand still or to contract the unique
redex of Lemma~\ref{unfold}. Either way both sides can continue
to~\eqref{eq:split}, giving related terms. Component steps preserve
the claim by compatibility. In the root case the corresponding
operator on the right is an abstraction, since all replaceable
terms are applications. Apply induction to the bodies and arguments.
On the left propagate their further reductions through substitution,
and on the right contract the root after those reductions.
Related substitution gives the claim.

Suppose $P$ reaches $B$ in $r$ parallel steps. We prove $Q\red B$
by induction on $r$. In zero steps $P=B$ has no replaceable
position. Otherwise use the claim on the first step, then pass
the remaining $r-1$ parallel steps across $P'\red P''$ by repeated
diamonds. This gives $r-1$ parallel steps from $P''$ to $B$,
since every parallel reduct of $B$ is $B$. The induction hypothesis
applies to $P''\sim Q''$. Symmetry finishes the proof.
\end{proof}

By~\eqref{eq:outputs} and confluence of $\beta$ these two
propositions apply also to all $\Psi_p c_n$. Their denotations
agree by Proposition~\ref{scott} and $\beta$-soundness.

\section{Finite hits on an infinite stream}\label{hit}

To separate two states in $\Ho$ we will feed them the same
infinite stream of closed arguments. The test asks whether some
finite computation reaches a specified self-application with the
right arguments. There are two difficulties. An arbitrary
reduction can contract the self-application before we inspect it.
Also, a context can duplicate the term under test before using it
as a function. We handle the first by extending the finite input,
and the second by working backwards along a finite machine run.

\subsection{The test}

For an infinite sequence $\veca=(A_i)_{i\ge0}$ write
$\veca_{[i,j)}$ for the list $A_i,\ldots,A_{j-1}$. Juxtaposition
of a term and a list denotes successive application. Fix
$0=b_0<b_1<\cdots$ and states
\[
             D_k=W W\,\vec N_k ,
\]
where $W$ is a closed $\beta\eta$-normal abstraction and each
$\vec N_k$ is a finite list. All $A_i$ and all entries of
$\vec N_k$ are closed $\beta\eta$-normal forms.
Assume that each $D_k$ is solvable and that
\begin{equation}\label{eq:route}
            D_k\veca_{[b_k,b_{k+1})}\bred D_{k+1}
\end{equation}
by a reduction starting with the contraction of $W W$.
The stream need not be computable.

For a closed term $P$ at offset $t$, define
\begin{equation}\label{eq:good}
 \cG_t(P)\ \Longleftrightarrow\
     \exists k,m\quad m\ge\max(t,b_k),\qquad
     P\veca_{[t,m)}\bred D_k\veca_{[b_k,m)} .
\end{equation}
The two lists must end at the same \emph{absolute} position.
Any larger $m$ works with the same $k$, by appending arguments.
In particular
\begin{equation}\label{eq:shift}
    \cG_t(P)\ \Longleftrightarrow\
    \cG_u(P\veca_{[t,u)})\qquad(u\ge t).
\end{equation}
If $\cG_t(P)$, we may complete the input to a block boundary
$b_j\ge m$ and use~\eqref{eq:route} repeatedly to reach $D_j$.
Thus $P$ is solvable. Indeed an unsolvable remains so upon
application, and solvability is invariant under $\beta\eta$-conversion.
Equivalently, for a closed term solvability means that some
finite list of closed arguments takes it to $\I$ by $\beta$-reduction
\cite[Theorem~8.3.14]{Bar}.

\begin{theorem}[Finite-hit invariance]\label{invariance}
Under the hypotheses above, if $M,N$ are closed and $M\ew N$, then
for every closed context $C$ and every $t$,
\[
                \cG_t(C[M])\quad\Longleftrightarrow\quad\cG_t(C[N]).
\]
\end{theorem}

\subsection{Projecting a reduction past a hit}

We shall also use a version with a fresh constant $\xi$ and one
rule $\xi\to B[\xi]$ for a fixed closed context $B$. In this
version $D_k=\xi\,\vec N_k$ and~\eqref{eq:route} starts by
unfolding $\xi$. Write $\twoheadrightarrow$ for the reduction
in use, allowing the extra rule only in the marked version.
The marked version will require just the next lemma, without
the solvability hypothesis.

\begin{lemma}\label{project}
In either version, $\cG_t(P)$ and $P\twoheadrightarrow Q$
imply $\cG_t(Q)$. The converse holds as well.
\end{lemma}
\begin{proof}
Extend parallel $\beta$-reduction by
$\lambda x.Hx\parred H'$ when $H\parred H'$ and
$x\notin\mathrm{FV}(H)$, and in the marked case by
$\xi\parred\xi$ and $\xi\parred B[\xi]$. Parallel substitution
still holds. Choose bound variables fresh for the substitutions
in the $\eta$ case, and use closure of $B[\xi]$ in the constant
case. Every parallel step is a finite reduction.

For the one-step diamond, induct on the size of the source.
Matching rules use component diamonds and parallel substitution.
At $\xi$ the two choices meet at $B[\xi]$. A root $\beta$-step
against a component step retaining the operator's abstraction
works as in Proposition~\ref{context}. If that abstraction is
$\eta$-contracted, the source is $(\lambda x.Hx)A$.
Both results are parallel reducts of the smaller term $H A$,
by parallel substitution for $x$ in the body step.
For a root $\eta$-step against a component step from
$\lambda x.Hx$, a body step to $H'x$ lets us join the two
reducts of $H$ and contract $\eta$ on the retained side.
If the body contracts a root $\beta$-redex, write $H=\lambda y.P$.
The retained abstraction $\lambda x.P'[x/y]$ is a parallel
reduct of $H$ up to renaming, so induction on $H$ applies.

For the forward implication it suffices to take one step from
$P$ to $Q$. Choose a witness $k,m$ in~\eqref{eq:good}, increasing
$m$ to at least $b_{k+1}$. Pass the step along the witnessing
reduction by successive diamonds. We obtain
\[
     Q\veca_{[t,m)}\twoheadrightarrow Z,\qquad
     D_k\veca_{[b_k,m)}\parred Z .
\]
The last parallel step either changes nothing or performs exactly
the first contraction of~\eqref{eq:route}, since all other components
are normal. In the latter case finish that block to obtain
$D_{k+1}\veca_{[b_{k+1},m)}$. Either case witnesses $\cG_t(Q)$.
For the converse prepend the given reduction.
\end{proof}

\subsection{Detecting a hit by a finite run}

Return to the unmarked version. A state $(P;L;t)$ of the machine
has a closed head term $P$, a finite list $L$ of closed arguments,
and the unread stream starting at $t$. Use the moves
\begin{align*}
      (P Q;L;t)&\longrightarrow(P;Q::L;t),\\
      (\lambda x.B;Q::L;t)&\longrightarrow(B[Q/x];L;t),\\
      (P;L;t)&\longrightarrow(P;L\cdot A_t;t+1),
\end{align*}
where $L\cdot A_t$ appends at the end. Each move preserves
$\cG_t(P L)$, with the indicated change of offset, by
Lemma~\ref{project} and~\eqref{eq:shift}.

A state is a \emph{hit} if for some $k,m$ with $m\ge\max(t,b_k)$
the lists
\begin{equation}\label{eq:hit}
       (P,L,\veca_{[t,m)})\qquad\text{and}\qquad
       (W,W,\vec N_k,\veca_{[b_k,m)})
\end{equation}
have the same length and each entry on the left reduces by
$\beta\eta$ to the corresponding entry on the right. In particular
a hit implies $\cG_t(P L)$. Write $\mathsf{Run}(P;L;t)$ if a
finite sequence of moves, possibly empty, leads to a hit.

\begin{lemma}\label{run}
For every closed $P$,
\[
        \cG_t(P)\quad\Longrightarrow\quad
       \exists m\ge t\quad
       \mathsf{Run}(P\veca_{[t,m)};[];m).
\]
\end{lemma}
\begin{proof}
The target of the reduction in~\eqref{eq:good}, started with empty stack at
$m$, reaches a hit by pushing its arguments. We show how to pull
this run back over any finite $\beta\eta$-reduction of the head.

First, if $\mathsf{Run}(P;L;t)$ then
$\mathsf{Run}(P;L\cdot A_t;t+1)$. Induct on the run. At a hit
increase $m$ by one, appending the same argument on both sides
of~\eqref{eq:hit}. A push or a pop commutes with the new last
argument. If the first move fetches an argument from the stream,
we are already at its successor state.

For the pullback, let $\triangleright$ be generated by variable
reflexivity, compatibility with application and abstraction, and
\[
   \frac{B[A/x]\triangleright Q}
        {(\lambda x.B)A\triangleright Q}
   \qquad
   \frac{P\triangleright Q}{\lambda x.Px\triangleright Q}
       \quad(x\notin\mathrm{FV}(P)).
\]
It contains reflexivity and all single $\beta\eta$-steps, implies
$\bred$, and is stable under pointwise related simultaneous
substitution. For the last statement induct on the derivation,
using composition of substitutions in the first displayed rule
and fresh binders in the second.

We prove the following implication for every offset $t$, closed
heads $P,Q$ and closed stacks $L,K$, extending $\triangleright$
pointwise to stacks.
\[
 \mathsf{Run}(Q;K;t),\quad P\triangleright Q,\quad L\triangleright K
   \quad\Longrightarrow\quad \mathsf{Run}(P;L;t).
\]
Induct on the run from $Q$, keeping $P$ and $L$ arbitrary.
At a hit, compose the component reductions. For a fetch use
$A_t\triangleright A_t$. For a push or pop inspect the derivation
of $P\triangleright Q$. Strip any final applications of the two
displayed rules by a subsidiary induction on this derivation.
The first rule is replayed by a push and a pop. For the second,
write the expanded head as $\lambda x.Rx$. With a nonempty stack
a pop and a push suffice. With an empty stack the subsidiary
induction first gives $\mathsf{Run}(R;[];t)$. By the previous
paragraph $\mathsf{Run}(R;[A_t];t+1)$, and we reach this state by
\[
\begin{aligned}
 (\lambda x.Rx;[];t)&\longrightarrow(\lambda x.Rx;[A_t];t+1)\\
 &\longrightarrow(RA_t;[];t+1)\longrightarrow(R;[A_t];t+1).
\end{aligned}
\]
Once the final rule is structural, the two heads have the same
outer constructor. Synchronize the push using the related
arguments, or the pop using related substitution, and invoke the
induction hypothesis on the shorter run. Applying this pullback
once for each reduction step gives the desired run.
\end{proof}

\subsection{Transferring a run through a context}

Only at a hit do we compare the components of the stack.
The following finite normal form property makes these comparisons
insensitive to the remaining occurrences of the hole.

\begin{lemma}[Finite normal form rigidity]\label{rigid}
If $P\ew Q$, both terms are closed and $Q$ is $\beta\eta$-normal,
then $P\bred Q$.
\end{lemma}
\begin{proof}
Morris's theory $\hstar$ compares $\beta$-normalizability in
all contexts. It contains the sensible theory of B\"ohm tree
equality and satisfies $(\omega)$ by Intrigila, Manzonetto and
Polonsky~\cite[\S2.2 and Theorem~4.19]{IMP}. Thus
$\Ho\subseteq\hstar$. In the empty context $P$ therefore has
a $\beta$-normal form $P'$. By Hyland's characterization
\cite[Definition~2.3 and Theorem~2.5]{IMP}, the B\"ohm trees of
$P'$ and $Q$ have a common finitary $\eta$-expansion.
For a finite normal form this expansion is finite. At each of
its finitely many nodes one adds finitely many arguments, each
a finite $\eta$-expansion of a fresh variable. Contracting these
expansions from the leaves up gives the original normal form.
Hence $P'=_{\beta\eta}Q$, and confluence gives $P\bred Q$.
\end{proof}

\begin{lemma}\label{transfer}
Suppose $M\ew N$ are closed and that for all finite closed stacks
$L$ and all offsets $t$,
\begin{equation}\label{eq:hole}
                   \cG_t(M L)\ \Longrightarrow\ \cG_t(N L).
\end{equation}
Then $\cG_t(C[M])$ implies $\cG_t(C[N])$ for all closed contexts
$C$ and all $t$.
\end{lemma}
\begin{proof}
Take the finite run given by Lemma~\ref{run} for $C[M]$.
Keep the original holes in $C$ as a new symbol $\Hole$, copying
or erasing them under substitution. Before a push or pop whose
head term is $\Hole$, insert a move replacing that head by an
unmarked $M$. Filling every remaining hole with $M$ recovers
the given run, with the inserted moves becoming identities.
Such a lift exists one move at a time, since the terms inserted
at holes are closed and substitution commutes with filling.
The final state is a hit after filling by $M$.

Induct backwards along the lifted run. At each state $(P;L;u)$
we prove $\cG_u(P[N]\,L[N])$, filling every remaining hole in
both the head and the stack with $N$.
At the final state each entry on the left of~\eqref{eq:hit}
filled by $M$ reduces to a closed $\beta\eta$-normal form.
By congruence, $M\ew N$, and Lemma~\ref{rigid}, the same
reductions to the prescribed forms exist after filling by $N$.
This gives a hit. Ordinary moves after filling by $N$ still
preserve the test. At an inserted move from $\Hole$ to $M$ the
induction hypothesis gives the left side of
\[
        \cG_u(M\,L[N])\quad\Longrightarrow\quad\cG_u(N\,L[N]).
\]
Both sides use exactly the same closed stack. All its copies of
the hole have already been filled by $N$, so~\eqref{eq:hole}
applies directly.
At the initial state use~\eqref{eq:shift} to remove the prefetched
arguments.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{invariance}]
Induct on the derivation in the closed presentation of
Lemma~\ref{closed}, keeping all contexts and offsets in the claim.
The $\beta$ case follows from Lemma~\ref{project}, and the
equivalence and context rules follow immediately, using composition
of contexts. For two unsolvables, neither can pass the test on any
closed stack, so Lemma~\ref{transfer} applies in both directions.

For an application of $(\omega)$ we have the induction hypothesis
for $M X\ew N X$ for each closed $X$. On a nonempty stack
$L=X::K$, use it with context $\Hole\,K$. For the empty stack
use~\eqref{eq:shift} with $u=t+1$ and the hypothesis for
$M A_t\ew N A_t$ at offset $t+1$. Thus~\eqref{eq:hole} holds in
both directions. Lemma~\ref{transfer} applies, using the conclusion
$M\ew N$ of the rule for finite normal form rigidity.
\end{proof}

\section{Paths and provability}\label{path}

We can now determine which tree states are equal to the reference.
The depth will vary even when we stay at a single node enumerating
its children.

\begin{theorem}\label{reduction}
For every program $p$, tag $t$, depth $j$ and node $s$,
\[
        P_j^{p,t}(s,0)\ew B_{j,0}
           \quad\Longleftrightarrow\quad\barp_p(s).
\]
\end{theorem}

\subsection{Well-founded induction}

Suppose $\barp_p(s)$. We prove the equation simultaneously for
all depths by induction on this predicate. At an inactive node
\eqref{eq:exit} gives the result. At a live node fix a closed
argument $X$ and put $X_0=X$, $X_{n+1}=X_n\Omega$. Then $X_m$
is unsolvable for some $m$ \cite[Lemma~1.8]{IMP}. Indeed take
$m=0$ if $X$ is unsolvable. Otherwise take the number of leading
binders of a head normal form of $X$. Since $X$ is closed, its
head variable gets replaced by $\Omega$.

For $n=m,m-1,\ldots,0$ prove
\[
              P_{j+n}(s,n)X_n\ew B_{j+n,n}X_n .
\]
By~\eqref{eq:ref} and~\eqref{eq:active} both terms reduce to
pairs. The left entries are equal in $\Ho$ by the induction
hypothesis at $s*n$ and depth $j+n+1$. The right entries are
\[
 X_n\bigl(P_{j+n+1}(s,n+1)X_{n+1}\bigr),\qquad
 X_n\bigl(B_{j+n+1,n+1}X_{n+1}\bigr).
\]
At $n=m$ both are unsolvable. At smaller $n$ use the equality
already proved at $n+1$. Thus the equation at $n=0$ holds for
every closed $X$. Rule $(\omega)$ gives the required result.

\subsection{Selecting one child}

Write $X^{[r]}$ for a list of $r$ copies of $X$. For $m\ge0$ let
\[
      Y_m=\lambda x_1\cdots x_m z.z x_1\cdots x_m,\qquad
      \pi_i^m=\lambda x_1\cdots x_m.x_i\quad(1\le i\le m).
\]
Make a block $\mathbf a(m)$ by starting with $Y_m$, appending
the lists
\[
       \bigl(\KK,\ \I^{[m-1-n]},\ \pi_{n+1}^m\bigr)
                    \qquad(n=0,\ldots,m-1)
\]
in order, and ending with $\K$. In particular $\mathbf a(0)$
is $(\I,\K)$. These arguments are closed $\beta\eta$-normal forms.

\begin{lemma}\label{block}
For any $j,m$, and for the input state whenever $\li_p(s)$,
\begin{align*}
 B_{j,0}\,\mathbf a(m)&\red B_{j+m+1,0},\\
 P_j(s,0)\,\mathbf a(m)&\red P_{j+m+1}(s*m,0).
\end{align*}
Both reductions can start with the unique kernel contraction
and stop before contracting the self-application in the target.
They also work when the recurring self-application is marked
by a constant with that contraction as its unfolding rule.
\end{lemma}
\begin{proof}
At turn $n<m$ the current selector is $A=Y_m\Omega^{[n]}$.
Applying $\Phi(L,R)$ to $A$ and then $\KK$ gives $A(R(A\Omega))$.
For every $Z$ we have
\[
     Y_m\Omega^{[n]}\, Z\,\I^{[m-1-n]}\,\pi^m_{n+1}\red Z .
\]
So the rest of the list for turn $n$ leaves $R(A\Omega)$,
which advances both the depth and the counter by one.
At $n=m$ the final $\K$ selects the left entry. This advances
the depth once more and resets the counter to zero.
Lemma~\ref{unfold} permits each expansion to start at the
designated redex and leaves the next applications untouched.
The same reasoning applies at the marked constant.
\end{proof}

\subsection{Keeping a self-application along an infinite path}

Let $s_0,s_1,\ldots$ be an infinite path in $p$ with digits $m_k$.
Concatenate the blocks $\mathbf a(m_k)$ to obtain a stream
$\veca$ with block boundaries $b_k$. Take $j_0=j$ and
$j_{k+1}=j_k+m_k+1$. The states
\[
               D'_k=P_{j_k}^{p,t}(s_k,0)
\]
obey~\eqref{eq:route} by Lemma~\ref{block}. So do the states
$D_k=B_{j_k,0}$. The former have kernel $U_p^t$, the latter $V$.

\begin{lemma}\label{marker}
For every $m$ every $\beta\eta$-reduct of
$D'_0\veca_{[0,m)}$ contains the literal subterm $U_p^t U_p^t$.
\end{lemma}
\begin{proof}
Write $W'=U_p^t$. There is a closed context $B$ with root step
$W'W'\to_\beta B[W'W']$, obtained by replacing $u u$ in the
kernel body by the hole. Mark the initial self-application by
$\xi$, with rule $\xi\to B[\xi]$. Erasing the mark substitutes
$W'W'$ for $\xi$.

Every single $\beta\eta$-step from an erasure lifts to the marked
system. Inside the erased mark the only possible step is its
root contraction. At its boundary, $W'W'$ is an application,
so it cannot supply the operator abstraction of an enclosing
$\beta$-redex. Its last argument is an abstraction, so the whole
application cannot be the body $H x$ of an enclosing $\eta$-redex.
All remaining steps lift by compatibility and substitution,
since the erasure is closed. Thus any given finite reduction
lifts step by step.

Use the marked version of Lemma~\ref{project} with marked states
$\xi\gamma d_{j_k}c_{s_k}c_0$. These satisfy the required block
reductions by Lemma~\ref{block}. The initial marked state passes
the marked test at offset zero. By~\eqref{eq:shift}, after
appending the first $m$ arguments it passes at offset $m$, even
if $m$ lies inside a block. Hence the endpoint of the lifted
reduction still passes at $m$. This requires a mark at that
endpoint, since the additional arguments contain none and no
rule can create a first mark. Erasure proves the claim.
\end{proof}

The unmarked test with targets $D_k$ accepts $D_0$ at offset
zero. It rejects $D'_0$ by Lemma~\ref{marker}, since a target
$D_k\veca_{[b_k,m)}$ has the unique redex $V V$ and
$V\ne U_p^t$. Every $D_k$ is solvable by~\eqref{eq:split}.
Theorem~\ref{invariance} gives $D'_0\ne_\omega D_0$.
This proves the converse in Theorem~\ref{reduction}.

The same argument separates two input states with distinct
tags for a fixed program when at least one admits an infinite
path. Start at depth $j$ and counter zero on both sides and
use the path of the first state. If the second stays live
on the same digits, its successive states serve as targets
$D_k$ with the other kernel. If it first becomes inactive
after $k$ blocks, apply those blocks to both sides. The
second reduces to $B_{j_k,0}$ and the first still has an
infinite path, so Theorem~\ref{reduction} separates the
results. Thus the two input states are equal exactly when
both satisfy the bar predicate.

\subsection{Completeness with one varying numeral}

\begin{proof}[Proof of Theorem~\ref{barendregt}]
Fix the reference $B_*$. For every $\pione$ set $E$ choose a
program $p$ as in~\eqref{eq:tree}. Then
\[
      e\in E\quad\Longleftrightarrow\quad
          P_0^{p,e}(r_e,0)\ew B_*
\]
by~\eqref{eq:bar} and Theorem~\ref{reduction}. The map taking
$e$ to the code of the term on the left of the equation is
primitive recursive. It inserts $c_e$ at the tag positions of
a fixed expression and $c_{e(e+1)}$ at the state position.
It is injective by the tags. Thus the class
\[
              E_*=\{\code M:M\text{ closed},\ M\ew B_*\}
\]
is hard, and so are both word problems by pairing with the fixed
right-hand code and using Lemma~\ref{closed}. All three upper
bounds follow from Proposition~\ref{upper}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{joint}]
Compile $E_*$ itself by~\eqref{eq:tree}, and fix $\Psi=\Psi_p$
for the resulting program. By~\eqref{eq:outputs} and
Theorem~\ref{reduction},
\[
      \{n:\Psi c_n\ew\Psi c_0\}=\{0\}\cup\{e+1:e\in E_*\}.
\]
The successor map is a primitive recursive injection reducing
$E_*$ to this set, and Proposition~\ref{upper} gives membership. The other assertions follow from
Section~\ref{common}. The construction in~\eqref{eq:psi} and
normality of $c_n$ leave just the root redex in each $\Psi c_n$.
\end{proof}

\section{The equivalence classes on the numeral instances}\label{classes}

Let $\He$ be the least sensible $\lambda$-theory containing
$\eta$-conversion. We determine its restriction to the same
numeral instances. The point of making every root live is that,
even for a well-founded input, the enumeration of its children
can continue down the right side of~\eqref{eq:branch} indefinitely.

\begin{theorem}\label{classification}
For any $\pione$ set $E$, put $E^+=\{0\}\cup\{e+1:e\in E\}$.
There is a closed $\beta\eta$-normal abstraction $\Psi_p$ whose
instances $M_n=\Psi_p c_n$ induce exactly the equivalence classes
on indices given in Table~\ref{tab:classes}. One may take the
same $\Psi_p$ as in~\eqref{eq:psi} with the program
of~\eqref{eq:tree}.
\end{theorem}

\begin{table}[ht]
\centering
\caption{Equivalence classes on the indices of the terms $M_n$.}
\label{tab:classes}
\begin{tabular}{@{}ll@{}}
\toprule
Relation on terms & Classes on $\nat$\\
\midrule
$\beta$, $\beta\eta$, or $\He$ & All singletons\\
$\Ho$ & $E^+$ and the singletons outside $E^+$\\
Equality in any fixed Scott model & One class\\
B\"ohm tree equality & One class\\
Identical $\beta$-normal results in all contexts & One class\\
\bottomrule
\end{tabular}
\end{table}

By~\eqref{eq:outputs} it suffices to compare the selected states
$B_*$ and $P_0^{p,e}(r_e,0)$. Section~\ref{common} proves the last
three rows, and Section~\ref{path} proves the second. We prove
pairwise separation in $\He$, which also gives the two conversion
claims.

\subsection{Confluence with unsolvable collapse}

Add to $\beta\eta$ the rule collapsing any unsolvable subterm
to $\Omega$. In the marked version include the unfolding
$\xi\to B[\xi]$ of Lemma~\ref{marker} and test unsolvability after
erasing the mark. Denote parallel reduction in either of these
systems by $\Rrightarrow$, allowing collapse as a new parallel
rule, and its reflexive transitive closure by $\Rrightarrow^*$.

\begin{lemma}\label{collapse}
Both parallel relations have the one-step diamond property.
Terms equal in $\He$ have a common unmarked reduct.
\end{lemma}
\begin{proof}
Each parallel step gives an equation in $\He$ after erasure,
and $\He\subseteq\Ho$. Thus it preserves solvability after erasure.
Indeed, abstract over all free variables on the two sides.
This preserves and reflects having a head normal form. A solvable
closed abstraction can be taken to $\I$ by a list of closed
arguments. Lemma~\ref{rigid} transfers this test to the other side,
which is therefore solvable as well.

If the source is unsolvable after erasure, both parallel successors
can collapse to $\Omega$. Otherwise the proof of
Lemma~\ref{project} applies. Parallel substitution still holds since
unsolvability is preserved by substitution and the erased mark is
closed. In a root $\beta$ overlap the operator abstraction is solvable,
since the application is solvable. In a root $\eta$ overlap the body
is solvable, since its abstraction is solvable. Hence neither
subterm under inspection has a new collapse case.
This proves the diamonds. The unmarked system contracts each
unsolvable to $\Omega$ and includes $\beta\eta$. By confluence
the relation of having a common reduct is a congruence containing
all the generators of $\He$.
\end{proof}

Reductions from an erasure still lift to the marked system.
Decompose a parallel step into single steps. For $\beta\eta$
use the lifting argument of Lemma~\ref{marker}, and for collapse
use the definition by erasure. There can be no collapse strictly
inside the erased self-application, since its two components
are normal.

\subsection{Following the right branches}

Fix a fresh variable $v$, and let $v_n=v\Omega^{[n]}$.
For one selected state, let its sequence $S_n$ be
\[
            B_{n,n}v_n\qquad\text{or}\qquad
            P_n^{p,e}(r_e,n)v_n ,
\]
respectively. We also use the latter sequence with the
self-application of $U_p^e$ marked by $\xi$. Write
\[
                C_n^L[X]=\lambda z.z L\,(v_n X)
\]
with a fresh binder. Since the root is live, in all three cases
\begin{equation}\label{eq:right}
                  S_n\Rrightarrow^* C_n^L[S_{n+1}]
\end{equation}
for a suitable $L$. This follows from Lemma~\ref{unfold} with
selector $v_n$, since $v_n\Omega=v_{n+1}$. We will allow the
left entries $L$ to vary freely under reduction.

Call a term of the form
\[
     C_0^{L_0}\bigl[C_1^{L_1}[\cdots C_{k-1}^{L_{k-1}}[S_k]\cdots]\bigr]
\]
a layer of depth $k$ for this sequence. Depth zero means $S_0$.

\begin{lemma}\label{layers}
Every reduct of $S_0$ can be reduced further to a layer for its
sequence, in the corresponding unmarked or marked system.
\end{lemma}
\begin{proof}
The term $S_n$ is solvable after erasure by~\eqref{eq:right},
which exposes a head variable by ordinary $\beta$-reduction after
erasure. All its function prefixes are therefore solvable too.
Its numeral and guard arguments are normal. The copies of
$\Omega$ in $v_n$ only reduce to themselves, so the only possible
change in one parallel step from $S_n$ is the initial contraction
or marked unfolding in~\eqref{eq:right}.

In each enclosing $C_i^{L_i}$, both application spines are headed
by variables. The outer abstraction has last argument $v_i X$,
so no $\eta$-contraction applies. These constructors are preserved,
and $v_i$ is unchanged. Hence a parallel step from a layer can
reduce its left entries and perform at most the indicated initial
change in $S_k$. If it does, complete~\eqref{eq:right} to reach
a layer of depth $k+1$.

Start with the layer of depth zero. If a term already reduces
to a layer, pass any one parallel step from that term across this
reduction by the diamond of Lemma~\ref{collapse}. The successor
thus reduces to a parallel successor of the layer and hence to
another layer. Induction proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{classification}]
Suppose two distinct selected states are equal in $\He$.
At least one is an input state. Call its sequence $S_n$ and
the other sequence $T_n$. Their kernels $W_S,W_T$ are distinct
by Lemma~\ref{unfold}. Apply both states to $v$. By
Lemma~\ref{collapse}, $S_0,T_0$ have a common reduct.
Continue from it to a layer of depth $k$ for $T$ by
Lemma~\ref{layers}. Lift the reduction from $S_0$ to this layer,
marking $W_S W_S$.

In the lifted endpoint the $k$ right branches retain their shape.
Indeed the enclosing constructors on this route cannot be erased
marks, since they are abstractions or variable-headed applications.
The final subterm erasing to $T_k$ is mark-free. Its only possible
$\beta$-redexes after erasure are $W_T W_T$ and $\Omega$,
and $W_S$ differs from both $W_T$ and $\Delta$.
Further reductions preserve these $k$ enclosing branches and
keep the remaining right subterm mark-free. Marks in a left
entry cannot move into the right entry.

Yet by Lemma~\ref{layers} this endpoint reduces to a marked
layer for $S$. Its depth must be at least $k$, since each of the
first $k$ right branches starts with an abstraction and a marked
state starts with an application. Its innermost mark must therefore
lie in the mark-free right subterm, a contradiction.
\end{proof}

\section{Formal verification}\label{lean}

Theorems~\ref{joint} and~\ref{classification} are
\src{Joint.single_function} and \src{Joint.prescribed}.
Each uses \src{Joint.Slice} for the properties of one closed abstraction.
For the fixed class in Theorem~\ref{barendregt},
\src{Joint.ref_strong} gives primitive recursive injections.
Its corollary \src{Joint.ref_complete} uses computable injections.
Tables~\ref{tab:lean} and~\ref{tab:joint} group the declarations by
namespace. The declarations in \src{Joint/ScottExtras.lean}
belong to \src{Scott}.

In \src{HOmega}, \src{H} and \src{OpenH} present $\Ho$ on closed
and arbitrary terms. The predicates \src{SetPi11} and \src{Pi11}
use a universal set quantifier and~\eqref{eq:kleene}, respectively.
\src{CompleteSet} uses computable injections and \src{Universal.Strong}
uses primitive recursive injections. Lean proves Lemma~\ref{rigid}
directly by finite evaluation and closed tuples of increasing arity.

\begin{table}[H]
\centering
\caption{Lean declarations for the Scott models and the $\omega$-rule.}\label{tab:lean}
\small
\begin{tabular}{@{}l@{\qquad}l@{}}
\toprule
Result & Declarations\\
\midrule
\multicolumn{2}{@{}l}{\emph{Namespace} \src{Scott}}\\
\ref{main} & \src{incomplete}, \src{Witness.minimum}, \src{Witness.absorbs}\\
 & \src{Witness.noHeadLam_U}, \src{Witness.ne_betaEta}, \src{Witness.ne_beta}\\
\ref{meet}, \ref{bounded} & \src{Witness.core}, \src{Witness.Small.eval_le}, \src{Core.bounded_lub}\\
\ref{tests} & \src{compactly_generated}, \src{finite_of_top_compact}\\
\ref{Acpt} & \src{Core.algebraic}, \src{Core.compact_val}, \src{Core.finite_principal}\\
\ref{bottom} & \src{ReprOrder.hasBottom_of_continuous}\\
\ref{topA} & \src{Core.bounds_pair}, \src{Core.hasGreatest}, \src{Core.compact_below}\\
\ref{cuts} & \src{tail_approximants}, \src{tail_bound}, \src{Witness.head_greatest}\\
\ref{rep} & \src{Full.hasBottom}, \src{Full.model}, \src{Full.agrees}, \src{Full.minimum}\\
\midrule
\multicolumn{2}{@{}l}{\emph{Namespace} \src{HOmega}}\\
\ref{barendregt} & \src{complete_closed}, \src{complete_open}, \src{hardness}, \src{open_hardness}\\
\ref{closed} & \src{H.iff_models}, \src{sol_iff_beta_hnf}, \src{OpenH.closed_iff}\\
 & \src{OpenH.iff_instances}, \src{OpenH.least}, \src{close_iff}\\
\ref{upper} & \src{setPi11_iff}, \src{pi11_eq}, \src{membership}, \src{open_member}\\
\eqref{eq:tree} & \src{Represent.PR.correct}, \src{Represent.represent_tree}\\
\ref{invariance} & \src{Flow.sound_ctx}, \src{Flow.sound}\\
\ref{project} & \src{Par.diamond}, \src{Route.preserve}, \src{Flow.Good.back}\\
\ref{run} & \src{Run.replay}, \src{Run.red}, \src{Flow.runs_target}\\
\ref{rigid}, \ref{transfer} & \src{rigid}, \src{Run.transfer}, \src{Flow.transfer_good}\\
\ref{marker} & \src{Red.mark}, \src{Flow.Good.has_atom}, \src{disjoint}\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[H]
\centering
\caption{Lean declarations for the joint construction.}\label{tab:joint}
\small
\begin{tabular}{@{}l@{\qquad}l@{}}
\toprule
Result & Declarations in \src{Joint}\\
\midrule
\ref{joint} & \src{single_function}, \src{slice}, \src{psi_class}, \src{reflect_betaEta}\\
 & \src{psi_strong}, \src{psi_bohm_pair}, \src{psi_context_pair}, \src{scott_psi}\\
\ref{barendregt} & \src{ref_strong}, \src{ref_complete}, \src{ref_hard}, \src{output_injective}\\
\ref{normal-guard} & \src{gamma_ready}, \src{gamma_beta}, \src{gamma_small}, \src{gamma_approximants}\\
\ref{unfold} & \src{V_ne_U}, \src{U_injective}, \src{V_root}, \src{U_root}\\
 & \src{V_ready}, \src{U_ready}, \src{refAt_redex}, \src{value_redex}\\
 & \src{refWith_branch}, \src{valueWith_branch}, \src{valueWith_inactive}\\
\eqref{eq:outputs} & \src{psi_ready}, \src{psi_beta}, \src{psi_redex}, \src{output_redex}\\
\ref{scott} & \src{gamma_cuts}, \src{scott_lub}, \src{scott_least}, \src{Family.scott}, \src{full_psi}\\
\ref{bohm}, \ref{context} & \src{Family.split}, \src{Family.bohm}, \src{Family.beta_context}\\
\ref{reduction} & \src{forward}, \src{separate}, \src{reduction}, \src{pair_reduction}\\
\ref{block} & \src{project_value_beta}, \src{project_ref_beta}, \src{project_block}\\
 & \src{project_value_marked}, \src{project_ref_marked}\\
\ref{marker} & \src{Projection.marker}\\
\ref{classification} & \src{prescribed}, \src{classification}, \src{Heta.least}\\
 & \src{compile_live}, \src{psi_h}, \src{psi_heta}, \src{psi_beta_iff}, \src{psi_beta_eta}\\
 & \src{output_h}, \src{output_heta}, \src{Heta.Program.separate}\\
\ref{collapse} & \src{Heta.Parallel.diamond}, \src{Heta.meet}, \src{Heta.Label.lift}\\
\ref{layers} & \src{Heta.Productive.cofinal}, \src{Heta.Clear.disjoint}\\
\bottomrule
\end{tabular}
\end{table}

\end{document}